\documentclass[11pt]{article}
\newcommand{\PaperTitle}{\texorpdfstring
  {Orthogonal Realization Spaces\\and the Cubic Grid Conjecture}
  {Orthogonal Realization Spaces and the Cubic Grid Conjecture}}
\newcommand{\PaperShortTitle}{Orthogonal Realization Spaces}
\newcommand{\PaperDate}{November 30, 2026}
\newcommand{\PaperAuthor}{Chia Chuan Hsu}
\title{\PaperTitle}
\author{\PaperAuthor}
\date{\PaperDate}

\usepackage[a4paper,margin=23mm,top=22mm,bottom=20mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172D3A}
\definecolor{teal}{HTML}{126778}
\definecolor{rust}{HTML}{9B4223}
\definecolor{softteal}{HTML}{E3F2F2}
\definecolor{softrust}{HTML}{FAE9E2}
\definecolor{faint}{HTML}{ECF0F2}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
  pdftitle={\PaperTitle},pdfauthor={\PaperAuthor}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\paperheading}{%
  \thispagestyle{plain}
  {\color{teal}\rule{\linewidth}{1.1pt}}\par\vspace{3pt}
  {\color{ink}\LARGE\bfseries \PaperTitle\par}
  \vspace{5pt}
  \PaperAuthor
  \hfill \PaperDate\par
  \vspace{8pt}
}
\newenvironment{papersummary}{\small\noindent\textbf{Abstract}\par}{\par\vspace{4pt}}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\PP}{\mathbb P}
\newcommand{\OI}{\mathcal O}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\fr}{\mathrm{fr}}
\newtheorem{lemma}[theorem]{Lemma}

\begin{document}
\setlength{\parskip}{3pt plus .6pt}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\paperheading
\begin{papersummary}
We study the schemes of direction-injective orthogonal realizations of graphs in
projective dimension two. With a projective frame fixed in the incidence data,
the faithful orthogonal realization scheme is an open subscheme of the product
of the incidence scheme and \(\PGL_3\). Its projection is smooth and surjective
of relative dimension eight. Lee and Vakil's incidence universality then implies
that every singularity type of finite type over \(\ZZ\) occurs in an orthogonal
realization scheme of a connected bipartite graph without four-cycles. This holds
for both edge-only and faithful realizations. For simple rank-three matroids
with all rank-two flats listed, the edge-only realization scheme itself is an
explicit open of the projective matroid realization scheme. We give a
21-vertex graph with a three-dimensional orthogonal realization over a
characteristic-zero field \(K\) precisely when \(2\) is a square in \(K\).
It refutes the cubic grid conjecture of Arends, Ouaknine, and Wampler.
\end{papersummary}
\noindent\href{https://doi.org/10.5281/zenodo.24682260}{Zenodo preprint (DOI 10.5281/zenodo.24682260)}

\noindent\href{https://github.com/easyvibecoding/math/blob/50c861981b1fd0e2451022f6df1d05354f55c2ee/research/orthogonal-realization-spaces/OrthogonalRealizationSpaces.lean}{Lean~4 proof source}
\enspace\textbar\enspace
\href{https://github.com/easyvibecoding/math/blob/50c861981b1fd0e2451022f6df1d05354f55c2ee/research/orthogonal-realization-spaces/README.md#verification}{Reproduction instructions}

\section{Two realization schemes}
For a finite simple graph \(G\), let \(\OI(G)\) be the locally closed subscheme
of \((\PP^2_{\ZZ})^{V(G)}\) cut out by
\[
 v_i^{\mathsf T}v_j=0\quad(ij\in E(G)),
 \qquad [v_i]\ne [v_j]\quad(i\ne j).
\]
The inequalities remove the projective diagonals. The faithful scheme
\(\OI^{\mathrm f}(G)\) further requires \(v_i^{\mathsf T}v_j\ne 0\) for every
pair of distinct nonadjacent vertices. It is open in \(\OI(G)\). Here and below
a bilinear inequality is the complement of the zero locus of a section.
It requires a unit in local homogeneous coordinates on an arbitrary base.
The graphs represent labelled directions. Over a field we use nonzero
vectors up to scaling, with no normalization of length.

Let \(I\subseteq P\times L\) be a finite labelled point--line incidence datum.
Write \(X_I\) for the scheme of exact realizations in
\((\PP^2)^P\times(\PP^{2*})^L\), with same-family diagonals removed and with
\(p^{\mathsf T} n_l=0\) exactly on \(I\). The incidence graph \(G_I\) uses the
disjoint union \(P\sqcup L\) as its vertices and \(I\) as its edges. The standard
pairing identifies the dual plane with the projective plane of line normals.
Under this identification \(\OI^{\mathrm f}(G_I)\) is the open of \(X_I\)
where point and normal directions differ across the two families and all
same-family dot products between distinct labels are nonzero. The equations
and opens agree on arbitrary base schemes.

\section{Projective normalization and the fibers}
Fix four distinct ordered point labels. Their frame locus \(X_I^{\fr}\)
is the open where every triple of the four points has nonvanishing
determinant. Let \(F_I\) be the fiber where those labels have coordinates
\(
[1:0:0], [0:1:0], [0:0:1], [1:1:1]
\)
in that order. Use the same superscript \(\fr\) on orthogonal schemes to
restrict to this frame locus.

\begin{lemma}[A dual shear]\label{lem:shear}
Every exact realization over an infinite field \(K\) can be made a faithful,
direction-injective orthogonal realization by acting by \(T\) on the points
and \(T^{-\mathsf T}\) on the normals, for some \(T\in\operatorname{GL}_3(K)\).
For a finite field with \(q\) elements, the same construction works whenever,
with \(a=|P|\) and \(b=|L|\),
\[
 q>\max\left\{4a+2b+12,\;
 2\left(ab+\binom{a}{2}+\binom{b}{2}\right)\right\}.
\]
\end{lemma}

\begin{proof}
For a parameter \(t\), put \(u=(1,t,t^2)^{\mathsf T}\) and
\(v=(-t-t^4,1,t^2)^{\mathsf T}\). We have \(v^{\mathsf T}u=0\). Choose \(t\)
where \(u^{\mathsf T}u\), \(v^{\mathsf T}v\), all \(v^{\mathsf T}p\) and all
\(u^{\mathsf T}n\) are nonzero. These are nonzero polynomials in every
characteristic. The two norms have leading coefficient \(1\), and the
coordinate polynomials of each of \(u,v\) are linearly independent. Their
respective degrees are at most \(4,8,4,2\).

Set \(T_s=1+suv^{\mathsf T}\). Its inverse is \(1-suv^{\mathsf T}\),
so the transformed pair \(p'=T_sp\), \(n'=T_s^{-\mathsf T}n\) satisfies
\(p'^{\mathsf T}n'=p^{\mathsf T}n\). Distinct directions in one family remain
distinct by invertibility. To exclude \([p']=[n']\), it suffices that
\[
 (u^{\mathsf T}p')(v^{\mathsf T}n')-(v^{\mathsf T}p')(u^{\mathsf T}n')
\]
be nonzero. Its quadratic coefficient is
\(- (v^{\mathsf T}p)(u^{\mathsf T}n)(u^{\mathsf T}u)(v^{\mathsf T}v)\).
The quadratic coefficient in the dot product of two transformed points is
\((v^{\mathsf T}p_i)(v^{\mathsf T}p_j)(u^{\mathsf T}u)\), and for two normals
it is \((u^{\mathsf T}n_i)(u^{\mathsf T}n_j)(v^{\mathsf T}v)\).
All these coefficients are nonzero. Choose \(s\) away from the roots.
Counting the maximum number of forbidden values separately for \(t\) and
\(s\) gives the finite-field bound.
\end{proof}

\begin{theorem}[Framed transfer]\label{thm:framed}
The scheme \(\OI^{\mathrm f}(G_I)^{\fr}\) is an open subscheme of
\(F_I\times_{\ZZ}\PGL_{3,\ZZ}\). Its projection to \(F_I\) is smooth,
surjective and of relative dimension eight. Each geometric fiber is an
integral rational variety. Over any infinite field the projection is also
surjective on rational points.
\end{theorem}

\begin{proof}
There is an isomorphism
\[
 F_I\times_{\ZZ}\PGL_{3,\ZZ}\ \xrightarrow{\ \sim\ }\ X_I^{\fr},
 \qquad (x,g)\longmapsto g\cdot x,
\]
where \(g\cdot x\) sends points by \(g\) and normals by \(g^{-\mathsf T}\).
To see the inverse over a base scheme, work locally with lifts of the first
three frame points as a basis of a free module. The fourth lift has three
unit coordinates in this basis because the three complementary triple
minors are units. Rescale the basis vectors by those coordinates. The new
basis matrix represents the unique projectivity carrying the standard
ordered frame to this one. Changing lifts changes this matrix only by a
common scalar, so the projectivity glues. Acting by its inverse recovers
the normalized configuration. This verifies the inverse on arbitrary bases.

The faithful conditions define the open described in Section 1. Projection
from the product is smooth of relative dimension eight because \(\PGL_3\)
is the determinant open of \(\PP^8_{\ZZ}\). Restriction to the open remains
smooth. Over each geometric point, Lemma~\ref{lem:shear} gives a point in the
fiber, since algebraically closed fields are infinite. The fiber is thus a
nonempty open of that determinant open. This proves surjectivity and the
geometric fiber claims. Applying the same shear over the field of a
rational point gives the last claim.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Latex, every node/.style={font=\small, align=center}]
  \node[draw=teal,fill=softteal,rounded corners,inner sep=8pt] (a) at (0,0)
    {\(F_I\)\\fixed frame};
  \node[draw=teal,fill=softteal,rounded corners,inner sep=8pt] (b) at (5,0)
    {\(F_I\times\PGL_3\)\\all projective frames};
  \node[draw=rust,fill=softrust,rounded corners,inner sep=8pt] (c) at (5,-2.2)
    {\(\OI^{\mathrm f}(G_I)^{\fr}\)\\faithful orthogonal realizations};
  \node[draw=teal,fill=softteal,rounded corners,inner sep=8pt] (d) at (10.3,-2.2)
    {\(\OI(G_I)^{\fr}\)\\edge-only realizations};
  \draw[->] (b) -- (a) node[midway,above] {projection};
  \draw[->] (c) -- (b) node[midway,right] {open};
  \draw[->] (c) -- (d) node[midway,above] {open};
  \draw[->,thick,teal] (c) -- (a) node[midway,below left] {smooth surjection};
\end{tikzpicture}
\caption{The normalized incidence scheme supplies the local singularity
type. Allowing the projective frame to vary adds eight smooth dimensions.}
\end{figure}

\section{Universality on graphs without four-cycles}
Use the singularity types of Lee and Vakil~\cite{lee-vakil}. They are
equivalence classes of pointed schemes under the relation generated by
smooth morphisms of pointed schemes. In this sense a smooth parameter
does not change the singularity type.

\begin{theorem}[Universality]\label{thm:universality}
Every singularity type of finite type over \(\ZZ\) occurs on each of
\(\OI^{\mathrm f}(G)\) and \(\OI(G)\) for some finite connected bipartite
graph \(G\) without a four-cycle, at the same point of the two schemes.
\end{theorem}

\begin{proof}
Lee and Vakil's universality theorem for schemes supplies a framed exact
incidence scheme \(F_I\) and a point of the desired singularity type.
Each labelled line contains labelled points. Its incidence graph is
bipartite. A four-cycle would require two distinct projective lines
through two distinct projective points over a geometric residue field,
which is impossible at the chosen realization.

If the graph is disconnected, choose a point label \(a_c\) in each component
\(c\). Add one new point label \(b\) and one new line label through \(b\)
and \(a_c\) for each \(c\). Specify no other new incidences, and require \(b\)
to avoid all old lines and all lines through pairs of old points. The last
conditions define an open in the relative projective plane of choices of
\(b\) over \(F_I\). Every geometric fiber is nonempty because only finitely
many lines are excluded. Over this open the new line normals are obtained
as cross products of the local lifts for \(b,a_c\). A unit minor ensures the
line normal is unique as a projective direction in families, as in
Lemma~\ref{lem:ring}. Thus the enlarged framed incidence scheme, restricted
to this open, projects smoothly and surjectively to \(F_I\).
The added labels join all components. The new lines have only \(b\) in
common with each other, and each has at most one point in common with any
old line, so no four-cycle is introduced.

Lift the chosen point through this smooth surjection when needed, then
through the projection of Theorem~\ref{thm:framed}. It retains its singularity
type by definition and lies in the faithful scheme of the resulting
connected graph. The faithful scheme and the frame locus are both open in
the edge-only scheme, so this point has the same type there.
\end{proof}

This argument transports scheme structure, including nonreduced local
structure. In particular it also applies to singularity types represented
in positive characteristic. Katz and Payne~\cite{katz-payne} give another
transfer of incidence universality, to tropical realization spaces, using
a smooth surjection with torus fibers.

\section{Rank-three matroids over fields and schemes}
Let \(M\) be a finite simple rank-three matroid. Use the incidence datum
\(I_M\) containing its points and all its rank-two flats. Let \(R_M\) be the
labelled projective realization scheme. Its defining conditions require
distinct directions and zero determinants on dependent triples, and
nonvanishing determinants on bases.

\begin{lemma}[Uniqueness on an invertible-minor chart]\label{lem:ring}
Over any commutative ring, let \(d=p\times q\). If \(d_k\) is a unit and
\(p^{\mathsf T}n=q^{\mathsf T}n=0\), then
\(n=(n_k/d_k)d\).
\end{lemma}

\begin{proof}
For \(k=3\), expand the two dot products to obtain
\(d_3 n_1=d_1 n_3\) and \(d_3 n_2=d_2 n_3\). The formula follows by
multiplying by \(d_3^{-1}\). Permuting coordinates proves the other charts.
\end{proof}

\begin{proposition}[Matroid realization scheme]\label{prop:matroid}
For \(I=I_M\), projection to the labelled points identifies \(X_I\) with
\(R_M\). The edge-only scheme \(\OI(G_I)\) is the open of \(X_I\) where no
point direction equals a line normal direction.
\end{proposition}

\begin{proof}
Given a realization in \(R_M\), choose a fixed pair of distinct labels in
each rank-two flat \(l\). The cross product of their lifts specifies a
line normal in families. Their directions are distinct at every geometric
point, so the opens where some cross-product coordinate is a unit cover
the base. For another label \(r\), the determinant of the pair and \(r\)
is the line evaluation at \(r\) with this normal. It vanishes for
\(r\in l\) and is invertible off \(l\) by the matroid conditions. Different
flats differ in at least one incident label, so their normals differ in
every geometric fiber.

Conversely, Lemma~\ref{lem:ring} shows that every line of an exact incidence
realization is the normal of its chosen pair, and projective nonvanishing
forces the multiplier to be a unit locally. Applying the same reasoning to
any pair in its flat, the exact incidences recover all the determinant
conditions. This construction and projection are inverse in families.

For the last assertion, take a geometric point of \(\OI(G_I)\). If a label
\(p\notin l\) were on line \(l\), take \(q\in l\). The flat through \(p,q\)
differs from \(l\). Both normals would be perpendicular to the two
independent point lifts, so they would be proportional. This contradicts
the deletion of the line diagonal. Thus every zero locus of an unspecified
point--line evaluation in \(\OI(G_I)\) has empty underlying space. The
scheme factors through the open where all those evaluations are invertible.
The only remaining extra condition from \(\OI(G_I)\) is the deletion of
the cross-family diagonals.
\end{proof}

\begin{proposition}[Infinite fields]\label{prop:fields}
For each infinite field \(K\), \(M\) is representable over \(K\) if and
only if \(G_{I_M}\) has a direction-injective orthogonal realization in
\(K^3\). Equivalently it has a faithful one.
\end{proposition}

\begin{proof}
Use Proposition~\ref{prop:matroid} for necessity of matroid representability
and Lemma~\ref{lem:shear} for the faithful realization of a representation.
\end{proof}
The graph built from all flats is connected and has no four-cycle because
each point pair has a unique rank-two join. The universality proof in
Section 3 uses the incidence data supplied by Lee and Vakil directly.

\section{A graph forcing a square root}
Define \(G_2\) with 11 point labels \(O,E,N,T,I,J,D,B,X,Y,Z\) and ten line
labels. Each row below lists line neighborhoods, with the points given as
strings of labels.
\[
\begin{array}{ccccc}
 OEIBX & ONJY & ENDZ & ETJ & NTI\\
 TDB & IJD & JXZ & DXY & BYZ
\end{array}
\]
The graph has 21 vertices and 34 edges. It is connected through the
frame points and their lines, and no two line labels have two common
neighbors, so there is no four-cycle.

\begin{theorem}[A characteristic-zero field test]\label{thm:square}
For a characteristic-zero field \(K\), the following are equivalent.
The graph \(G_2\) admits a direction-injective orthogonal realization over
\(K\), it admits a faithful one over \(K\), and \(x^2=2\) has a solution in
\(K\). Over \(\QQ\) the normalized exact incidence scheme of this graph is
\(\Spec(\QQ[x]/(x^2-2))\).
\end{theorem}

\begin{proof}
In an edge-only realization, \(O,E,N,T\) form a projective frame when the
vertices in the line part are read as normals. For every frame triple,
two of its pairs are joined by distinct listed lines. If the three points
were collinear those line directions would coincide. Normalize by the
frame so
\[
 O=[0:0:1],\qquad E=[1:0:0],\qquad N=[0:1:0],\qquad T=[1:1:1].
\]
The incidences give \(I=OE\cap NT=[1:0:1]\) and
\(J=ON\cap ET=[0:1:1]\). Next \(D=IJ\cap EN=[1:-1:0]\), and
\(B=TD\cap OE=[2:0:1]\). The other points lie on the three frame
lines. Their directions differ from \(E,N,E\), respectively, so they have
lifts \(X=(x,0,1)\), \(Y=(0,y,1)\), and \(Z=(z,-1,0)\).
The triples \(DXY,JXZ,BYZ\) give \(y=x,z=x,yz=2\) by expansion
of the determinants. Thus \(x^2=2\).

For the converse and the normalized scheme, take these coordinates over
the quadratic field \(A=\QQ[x]/(x^2-2)\). The line equations in the next
table follow by a cross product for each listed label. Substituting the
point lifts in the equations gives exactly the prescribed incidences
using \(x^2=2\). The point directions are distinct, and the ten lines are
distinct. Each required nonvanishing is therefore a unit over \(A\).
\begin{center}
\small
\begin{tabular}{@{}cl@{\hspace{12mm}}cl@{}}
\toprule
Labels & Evaluation at \([a:b:c]\) & Labels & Evaluation at \([a:b:c]\)\\
\midrule
\(OEIBX\) & \(b\)            & \(TDB\) & \(a+b-2c\)\\
\(ONJY\)  & \(a\)            & \(IJD\) & \(a+b-c\)\\
\(ENDZ\)  & \(c\)            & \(JXZ\) & \(a+xb-xc\)\\
\(ETJ\)   & \(b-c\)          & \(DXY\) & \(a+b-xc\)\\
\(NTI\)   & \(a-c\)          & \(BYZ\) & \(a+xb-2c\)\\
\bottomrule
\end{tabular}
\end{center}

The normalization argument works on arbitrary \(\QQ\)-schemes. Each
intersection and each joining line is determined on unit-minor charts by
Lemma~\ref{lem:ring}, using point--line duality for intersections.
The inequalities \(X\ne E,\ Y\ne N,\ Z\ne E\) put the indicated coordinates
in unit charts. The remaining equations are exactly \(y=x,\ z=x,\ x^2=2\),
and the construction over \(A\) certifies all the opens. The formulas give
inverse morphisms between the normalized incidence scheme and \(\Spec A\).
In fact the argument also forces every point--line nonincidence in an
edge-only realization over \(\QQ\), by the same formulas.

A root over \(K\) defines a map \(A\to K\), so the configuration over \(A\)
gives an exact incidence realization over \(K\). In characteristic zero,
\(K\) is infinite, and Lemma~\ref{lem:shear} gives a faithful orthogonal
realization over \(K\). Faithful implies edge-only.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=2.15,>=Latex, every node/.style={font=\small}]
  \draw[->,gray] (-.12,0) -- (2.18,0);
  \draw[->,gray] (0,-.12) -- (0,1.65);
  \draw[gray!70] (0,1) -- (1.3,1);
  \draw[gray!70] (1,0) -- (1,1.48);
  \draw[teal,thick] (0,1) -- (1,0);
  \draw[teal,thick,dashed] (0,1.4142) -- (1.4142,0);
  \draw[teal,thick] (2,0) -- (.56,1.44);
  \draw[rust,thick] (0,1) -- (1.4142,0);
  \draw[rust,thick] (0,1.4142) -- (2,0);
  \foreach \x/\y/\label/\dir in {
    0/0/O/below left,1/0/I/below,0/1/J/left,1/1/T/above right,
    2/0/B/below,1.4142/0/X/below,0/1.4142/Y/left}{
    \fill (\x,\y) circle[radius=0.024] node[\dir] {\(\label\)};
  }
  \node[align=left] at (1.83,1.26) {\(\color{teal}D\) at infinity};
  \node[align=left] at (1.76,.98) {\(\color{rust}Z\) at infinity};
\end{tikzpicture}
\caption{The positive-root branch in the affine chart. The teal lines
share direction \(D\), giving \(x=y\). The rust lines share direction \(Z\).
Their slopes are \(-1/x\) and \(-y/2\), which gives \(xy=2\).}
\end{figure}

Consequently \(G_2\) embeds over \(\RR\) and \(\QQ(\sqrt 2)\) and has no
such realization over \(\QQ\). Both orthogonal schemes over \(\QQ\)
are nonempty opens of \(\PGL_{3,A}\) by framed normalization and the forced
nonincidences. They are integral over \(\QQ\). Over \(\RR\) each has
two eight-dimensional algebraic irreducible components, distinguished by
\(x=\pm\sqrt 2\). The shear provides a faithful realization on both branches.
The field test applies to distinct projective directions; it need not
apply to conventions allowing several vertices on one direction.

\newpage
\section{The cubic grid conjecture}
\begin{proposition}\label{prop:grid}
The graph \(G_2\) is a counterexample to Conjecture~5 of Arends, Ouaknine,
and Wampler~\cite[Section 3]{aow}. It embeds over \(\RR\) but has no embedding
on an integer cubic grid of any resolution.
\end{proposition}

\begin{proof}
A rational realization can be scaled direction by direction to the boundary
of \([-1,1]^3\) by dividing each vector by the maximum absolute value of its
coordinates. Clearing the denominators simultaneously puts every vector on
the boundary of \([-N,N]^3\) with integer coordinates for a positive integer
\(N\). An integer grid embedding already gives a rational realization.
Apply Theorem~\ref{thm:square}.
\end{proof}

\section{Proof artifacts}
Lean 4 verifies the two field-existence equivalences for \(G_2\). It
certifies a real realization and rules out realizations with rational or
integer coordinates. Lean also checks the infinite-field matroid transfer,
the faithful shear, and the unit-minor formula over commutative rings.
The cubic grid proposition explains the equivalence between rational
realizability and cubic grid embeddability. The scheme identifications,
including the normalized incidence
scheme for \(G_2\), and the smooth transfer and universality theorems are
established by the written proofs rather than by the Lean formalization
linked above. The Python verifier checks
the graph and a faithful realization over \(\ZZ[\sqrt 2]\) for the integral
shear \(t=2,\ s=1\).

\section*{AI disclosure}
This manuscript and the accompanying verification materials were developed
with assistance from OpenAI's GPT-6.2 Sol.

\end{document}